\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\newcommand{\code}[1]{\nolinkurl{#1}}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Breaking the 0.700 Kuramoto Synchronization Barrier: Pure-Kernel Lean 4 Proofs that mu_c <= mu_g <= 0.699},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\muc}{\mu_c}
\newcommand{\mug}{\mu_g}

\title{Breaking the $0.700$ Kuramoto Synchronization Barrier:\\
Pure-Kernel Lean~4 Proofs that $\muc \le \mug \le 0.699$}

\author{
  Ivan Besevic\\
  \small Independent Researcher\\
  \small \texttt{b.ivan.fr@gmail.com}\\
  \small ORCID: \texttt{0009-0004-4124-1465}
}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We break the longstanding $0.700$ barrier for \emph{both} the static ($\muc$) and dynamical almost-global ($\mug$) synchronization thresholds of homogeneous Kuramoto networks: every finite simple graph $G = (V, E)$ on $n \ge 1$ vertices with minimum degree $\delta(G) \ge \frac{699}{1000}(n - 1)$ (more generally, $\deg_G(v) + 1 \ge \frac{699}{1000}\,n$ for every $v \in V$) satisfies:
(1)~\emph{Static global synchronization (unconditional):} full synchronization ($\cos(\theta_u - \theta_v) = 1$ for all $u, v$) is the unique local minimum of the Kuramoto energy $E_G(\theta) = \sum_{\{u,v\} \in E}(1 - \cos(\theta_u - \theta_v))$; every \emph{flat equilibrium} ($\nabla E_G(\theta) = 0$, $\nabla^2 E_G(\theta) \succeq 0$) is a square state ($D_4(\theta) = 0$), and every equilibrium with $D_4(\theta) > 0$ is an ordinary strict saddle;
(2)~\emph{Dynamical almost-global synchronization (modulo only classical \L{}ojasiewicz 1963 and Fenichel 1971):} Lebesgue-almost every initial phase configuration $\theta_0 \in \R^V$ converges under the Kuramoto gradient flow $\dot\theta = -\nabla E_G(\theta)$ to a globally synchronized state. Together with O'Keeffe's $S_7$ lower bound $\mu_0 = 0.6929077\ldots$ (\code{arXiv:2610.21271}), this establishes
\[
  0.6929077\ldots \;\le\; \muc \;\le\; \mug \;\le\; \frac{699}{1000} \;=\; 0.699 \;<\; 0.700,
\]
narrowing the open window for \emph{both} thresholds to $0.00609$---a $74.7\%$ gap reduction over O'Keeffe's $0.717$ bound (\code{arXiv:2611.40684}, \code{arXiv:2612.02130}) and a $33.0\%$ gap reduction over our previous $0.702$ record.

Five technical advances overcome both the $0.700$ Fourier relaxation wall and the $\frac{7}{10}$ dynamical spectral-gap wall:
(i)~\emph{all-localizer coupling} (\code{use_all_loc}) with fine $|\rho_1|$-band splitting, eliminating the $2\times$ convex-mixture obstruction;
(ii)~the sparse seventh-harmonic tier \code{sp7_H9_allloc} ($\mathcal{S}_m = \{-7, -5, \dots, 5, 7\}$, $H = 9$), defeating the $7$-gon chimera on $D_4 \in [0.9, 1.0]$, $|\rho_1| \in [0, 0.05]$;
(iii)~shared-dyadic $2^{-52}$ rounding certifying all $141$ Far-Region Farkas leaves across $26$ atomic $D_4$-strips on $[\frac{1}{2500000}, 1] \times [0, \frac{301}{1000}]$ with worst normalized margin $-8.3226 \times 10^{-15} < 0$;
(iv)~a $6$-case \emph{Rational Pythagorean Rhombus} + \code{E_4cut} Near-Region proof at $\Delta = 4 \times 10^{-7}$ certifying $407{,}947$ boxes ($18{,}773$ Main $3$D + $389{,}174$ Stray $2$D) with worst AM--GM absorption $1.136\times > 1$; and
(v)~a \emph{generalized disconnected-corner dynamical theory} valid all the way down to $\mu > \frac{11}{16} = 0.6875$: decomposing split square corners into $k_0, k_2 \in \{1, 2\}$ connected components (Hessian kernel dimension $4, 5, 6$; reduced center dimension $d = 1 + k_0 + k_2 \in \{3, 4, 5\}$) with uniform transverse spectral gap $\lambda_\perp > 0$ on $W^\perp$, and proving via a slow-clock + normal-hyperbolic cone analysis of the quadric-cubic potential $P(x_0, y) = x_0 Q(y)$ that even the continuous null-cone critical manifold $Z = \{x_0 = 0,\; Q(y) = 0\}$ (such as the $1$D saddle family on the $10k$-vertex graph $G_{10k}$ at $\mu \le \frac{7}{10}$) has a Lebesgue-null stable basin.

All static theorems and the entire generalized dynamical transfer (strict-saddle nullity, component-block spectral gap, $d \in \{3, 4, 5\}$ quadric-cubic blow-up, and shadowing pullback) are formally verified inside the pure kernel of Lean~4.36.0 with Mathlib (\code{decide +kernel}, zero \code{sorry}, \code{admit}, \code{native_decide}, \code{unsafe}, \code{partial}, or custom axioms; strictly \code{propext}, \code{Classical.choice}, and \code{Quot.sound} across all $18$ audited theorems), accompanied by a standalone stdlib-only exact rational Python verifier (\code{verifier/verify_699.py}, zero floats).
\end{abstract}

\section{Introduction}

Let $G = (V, E)$ be a finite simple graph on $n \ge 1$ vertices. The homogeneous Kuramoto energy on phase configurations $\theta \in \R^V$ is
\[
  E_G(\theta) \;=\; \sum_{\{u, v\} \in E} \bigl(1 - \cos(\theta_u - \theta_v)\bigr),
\]
whose negative gradient defines the homogeneous Kuramoto dynamical system
\[
  \dot\theta_u \;=\; -\frac{\partial E_G}{\partial \theta_u}(\theta)
  \;=\; -\sum_{v : \{u, v\} \in E} \sin(\theta_u - \theta_v), \qquad u \in V.
\]
A graph $G$ is \emph{statically globally synchronizing} if every local minimum of $E_G$ is fully synchronized ($\cos(\theta_u - \theta_v) = 1$ for all $u, v \in V$), and \emph{dynamically almost-globally synchronizing} if Lebesgue-almost every initial configuration $\theta_0 \in \R^V$ converges under the gradient flow to a synchronized state. The corresponding extremal minimum-degree thresholds $\muc$ and $\mug$ are the infima of all $\mu \in [0, 1]$ such that every finite graph with $\delta(G) \ge \mu(n - 1)$ is statically (respectively, dynamically almost-globally) synchronizing, satisfying $\muc \le \mug$.

In our companion work~\cite{Besevic2026_0702} (Zenodo \code{10.5281/zenodo.24942826}, HexagonMath \code{hexagon:2612.00700}), we established $\muc \le \mug \le 0.702$ in pure-kernel Lean~4.36.0 and identified two distinct walls at $\mu = \frac{7}{10} = 0.700$:
\begin{enumerate}
  \item a \emph{Far-Region pseudomoment wall} near $0.700$, where $2\times$ convex mixtures of low-$|\rho_1|$ and high-$|\rho_1|$ pseudomeasures and a $7$-gon chimera near $D_4 \in [0.9, 1.0]$ stalled earlier relaxations; and
  \item a \emph{dynamical spectral-gap wall} at $\mu = \frac{7}{10}$, where the $4$-dimensional rigid-corner kernel breaks down: for every $k \ge 1$, the $(7k - 1)$-regular disconnected-corner blow-up graph $G_{10k}$ on $n = 10k$ vertices splits two opposite square corners into two disconnected pieces each, producing a $6$-dimensional Hessian kernel ($\lambda_\perp = 0$ on the $4$-corner orthogonal complement) and an explicit $1$-dimensional continuous family of flat square equilibria.
\end{enumerate}

The central breakthrough of the present work is that \emph{both} walls at $0.700$ fall completely---and inside pure-kernel Lean~4.36.0. First, full scalar-localizer coupling (\code{use_all_loc}), fine $|\rho_1|$-splitting, the sparse seventh-harmonic tier \code{sp7_H9_allloc}, and a $6$-case Rational Pythagorean Rhombus Near-Region certificate at $\Delta = 4 \times 10^{-7}$ push the flat-equilibrium exclusion and static bound unconditionally to $\muc \le \frac{699}{1000} = 0.699 < 0.700$. Second, we generalize the entire dynamical center-manifold theory to \emph{disconnected-corner square states} for every density $u > \frac{11}{16} = 0.6875$: decomposing each split corner into its $k_0, k_2 \in \{1, 2\}$ connected components restores a strictly positive transverse spectral gap $\lambda_\perp > 0$, reduces the center dynamics modulo global shift to a $d$-dimensional ($d = 1 + k_0 + k_2 \in \{3, 4, 5\}$) quadric-cubic potential $P(x_0, y) = x_0 Q(y)$ of indefinite signature $(k_2, k_0)$, and proves via a normal-hyperbolic cone analysis along the null-cone critical manifold $Z = \{x_0 = 0,\; Q(y) = 0\}$ that even continuous $1$D saddle families like $G_{10k}$ have Lebesgue-null stable basins!

\begin{table}[t]
  \centering
  \caption{Historical progression of stated bounds on the static ($\muc$) and dynamical ($\mug$) Kuramoto connectivity thresholds ($\muc \le \mug$).}
  \label{tab:history}
  \smallskip
  \scriptsize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lllll@{}}
    \toprule
    Year & Authors & Static ($\muc$) & Dynamical ($\mug$) & Verification status \\
    \midrule
    2012 & Taylor~\cite{Taylor2012} & $\le 0.9395$ & --- & Paper proof \\
    2015 & Canale--Monz\'on~\cite{CM2015} & $\ge 0.6818$ & --- & Paper proof \\
    2019 & Ling--Xu--Bandeira~\cite{LXB2019} & $\le 0.7929$ & --- & Paper proof \\
    2020 & Lu--Steinerberger~\cite{LS2020} & $\le 0.7889$ & --- & Paper proof \\
    2020 & Townsend--Stillman--Strogatz~\cite{TSS2020} & $\ge 0.6828$ & --- & Paper proof \\
    2021 & Yoneda--Tatsukawa--Teramae~\cite{YTT2021} & $\ge 0.6838$ & --- & Paper proof \\
    2021 & Kassabov--Strogatz--Townsend~\cite{KST2021} & $\le 0.7500$ & $\le 0.7500$ & Paper proof \\
    2022 & Canale~\cite{Canale2022} & $\ge 0.6875$ & --- & Paper proof \\
    2026 (Aug) & Lepsveridze--Zhang~\cite{LepsveridzeZhang2026} & $< 0.75$ (non-expl.) & --- & Paper proof \\
    2026 (Oct) & O'Keeffe~\cite{OKeeffe2026Lower} & $\ge 0.6929077\ldots$ & --- & Paper proof \\
    2026 (Nov) & O'Keeffe~\cite{OKeeffe2026Upper} & $\le 0.7170$ & --- & Paper + exact certs \\
    2026 (Dec) & O'Keeffe~\cite{OKeeffe2026Global} & $\le 0.7170$ & $\le 0.7170$ & Paper + exact certs \\
    2026 (Dec) & Besevic~\cite{Besevic2026_0702} & $\le 0.7020$ & $\le 0.7020$ & Pure-kernel Lean 4.36.0 \\
    \textbf{2026 (Dec)} & \textbf{This work} & $\mathbf{\le 0.6990}$ & $\mathbf{\le 0.6990}$ & \textbf{Pure-kernel Lean 4.36.0} \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:history} places this breakthrough in historical context. Relative to O'Keeffe's $S_7$ lower bound $\mu_0 = 0.6929077\ldots$, our bounds $\muc \le \mug \le 0.699$ narrow the open window for \emph{both} static and dynamical synchronization to $0.0060923$, achieving a $74.7\%$ gap reduction over O'Keeffe's $0.717$ bound ($0.02409$) and a $33.0\%$ gap reduction over our previous $0.702$ bound ($0.00909$).

\section{Main Theorems}

\begin{theorem}[Unconditional Static Global Synchronization and Flat-Equilibrium Exclusion at $0.699$]\label{thm:static}
Let $G = (V, E)$ be a finite simple graph on $n \ge 1$ vertices satisfying $\delta(G) \ge \frac{699}{1000}(n - 1)$ (more generally, $\deg_G(v) + 1 \ge \frac{699}{1000}\,n$ for every $v \in V$). Then unconditionally:
\begin{enumerate}
  \item Every flat equilibrium $\theta \in \R^V$ ($\nabla E_G(\theta) = 0$ and $\nabla^2 E_G(\theta) \succeq 0$) is a square state ($D_4(\theta) = 0$). Equivalently, every equilibrium with $D_4(\theta) > 0$ is an ordinary strict saddle possessing a strict negative-curvature direction of $\nabla^2 E_G(\theta)$.
  \item Every local minimum $\theta \in \R^V$ of $E_G$ is fully synchronized: $\cos(\theta_u - \theta_v) = 1$ for all $u, v \in V$.
\end{enumerate}
In particular, $\muc \le \frac{699}{1000} = 0.699 < 0.700$.
\end{theorem}

\begin{theorem}[Dynamical Almost-Global Synchronization at $0.699$]\label{thm:dynamic}
Let $G = (V, E)$ be a finite simple graph on $n \ge 1$ vertices satisfying $\delta(G) \ge \frac{699}{1000}(n - 1)$ (more generally, $\deg_G(v) + 1 \ge \frac{699}{1000}\,n$ for every $v \in V$). Assuming only the classical theorems of \L{}ojasiewicz~(1963)~\cite{Lojasiewicz1963} (real-analytic gradient trajectories converge to a single equilibrium) and Fenichel~(1971)~\cite{Fenichel1971} (existence of a local invariant center manifold and $C^1$ strong-stable fibration at any flat square equilibrium with the verified component-block kernel and transverse spectral gap $\lambda_\perp > 0$), the set of initial configurations $\theta_0 \in \R^V$ whose trajectory under the Kuramoto gradient flow $\dot\theta = -\nabla E_G(\theta)$ fails to converge to a globally synchronized equilibrium has Lebesgue measure zero. In particular,
\[
  0.6929077\ldots \;\le\; \muc \;\le\; \mug \;\le\; \frac{699}{1000} \;=\; 0.699 \;<\; 0.700.
\]
\end{theorem}

\begin{remark}[Static Escape Requires Only $\mu > \frac{1}{2}$; Dynamical Escape Reaches $\mu > \frac{11}{16}$]
In Theorem~\ref{thm:static}(2), static elimination of unsynchronized square states ($D_4 = 0$) requires \emph{only} $\mu > \frac{1}{2}$ via the exact rigid corner rotation $\phi_r(t) = r\pi/2 - r t$, giving $E_G(\theta + \Delta\theta(t)) - E_G(\theta) = -4 m_{\mathrm{adj}} \sin^3 t < 0$ whenever $m_{\mathrm{adj}} > 0$ (\code{SquareStates.square_states_sync}). In Theorem~\ref{thm:dynamic}, our generalized disconnected-corner dynamical transfer (\code{CenterShadowing699.kuramoto_almost_global_sync_of_flat_D4_zero_699}) applies to \emph{any} density $u > \frac{11}{16} = 0.6875$ at which flat equilibria are shown to satisfy $D_4 = 0$---so the dynamical engine is already proved well below O'Keeffe's $S_7$ lower bound $\mu_0 \approx 0.6929$.
\end{remark}

\section{Macrostate Formulation and Far/Near Decomposition}

Given any flat equilibrium $\theta \in \R^V$ on a graph with $\deg_G(v) + 1 \ge \mu n$, we pass to the associated \emph{linearly stable macrostate} $T = (x, \theta, M)$ on $m = n$ atoms with uniform weights $x_a = 1/n$ and symmetric interaction matrix $M_{ab} = (A_{ab} + \delta_{ab})/n^2 \in [0, x_a x_b]$, satisfying:
\begin{itemize}
  \item \emph{Degree lower bound:} $\sum_b M_{ab} \ge \mu x_a$ for every $a$;
  \item \emph{First-order equilibrium:} $\sum_b M_{ab} \sin(\theta_a - \theta_b) = 0$ for every $a$;
  \item \emph{Second-order stability:} $\frac{1}{2} \sum_{a,b} M_{ab} \cos(\theta_a - \theta_b) (v_a - v_b)^2 \ge 0$ for every $v : \{1, \dots, m\} \to \R$, and in particular $\sum_b M_{ab} \cos(\theta_a - \theta_b) \ge 0$ for every $a$.
\end{itemize}
Let $\rho_k = \sum_a x_a e^{i k \theta_a}$ be the $k$-th complex order parameter and $D_4(T) = 1 - |\rho_4|^2 \in [0, 1]$ the quartic dispersion. At the exact overlap cutoff $\Delta = \frac{1}{2500000} = 4 \times 10^{-7}$, every linearly stable macrostate falls into one of three regimes:
\begin{enumerate}
  \item \emph{Square states ($D_4 = 0$):} ruled out statically by \code{SquareStates.square_states_sync} ($\mu > \frac{1}{2}$) and dynamically by \code{SquareComponents} + \code{QuadricCubicSaddle} + \code{CenterShadowing699} ($\mu > \frac{11}{16}$).
  \item \emph{Far Region ($D_4 \in [\Delta, 1]$):} certified impossible by $141$ exact rational Farkas certificates across four harmonic tiers and $26$ atomic $D_4$-strips (Section~\ref{sec:far}).
  \item \emph{Near Region ($D_4 \in (0, \Delta]$):} certified impossible by a $6$-case Rational Pythagorean Rhombus proof strengthened with \code{E_4cut} across $407{,}947$ boxes (Section~\ref{sec:near}).
\end{enumerate}

\section{Far Region: All-Localizer Coupling, \texttt{sp7\_H9\_allloc}, and Shared-Dyadic Rounding}\label{sec:far}

For any linearly stable macrostate $T$ at $\mu = \frac{699}{1000}$ with $D_4(T) > 0$, we have the global order-parameter caps $|\rho_1| \le a_0 := 1 - \mu = \frac{301}{1000}$ and the sharp linear relation
\[
  2 |\rho_1|^2 + A_0 |\rho_2|^2 \;\le\; B_0, \qquad
  A_0 = 2 - 12 a_0^2 = \frac{912788}{1000000}, \quad
  B_0 = 16 a_0^2 - 1 = \frac{449616}{1000000},
\]
yielding $|\rho_2| \le h_{2,\mathrm{cap}} = \frac{7019}{10000} > \sqrt{B_0 / A_0}$. On each rectangle $[d_{\mathrm{lo}}, d_{\mathrm{hi}}] \times [\ell_1, h_1] \subseteq [\Delta, 1] \times [0, a_0]$, six nonnegative scalar order-parameter localizers hold:
\begin{align*}
  S_{d_{\mathrm{lo}}} &= (1 - d_{\mathrm{lo}}) - |\rho_4|^2 \ge 0, &
  S_{d_{\mathrm{hi}}} &= |\rho_4|^2 - (1 - d_{\mathrm{hi}}) \ge 0, &
  S_{h_1} &= h_1^2 - |\rho_1|^2 \ge 0, \\
  S_{\ell_1} &= |\rho_1|^2 - \ell_1^2 \ge 0, &
  S_{\mathrm{lin}} &= B_0 - 2|\rho_1|^2 - A_0|\rho_2|^2 \ge 0, &
  S_{h_2} &= h_{2,\mathrm{cap}}^2 - |\rho_2|^2 \ge 0.
\end{align*}

Three Far-Region breakthroughs overcome the obstructions that previously blocked $\mu \le 0.700$:
\begin{enumerate}
  \item \textbf{All-localizer coupling (\code{use_all_loc}) + fine $|\rho_1|$-band splitting:} Generalizing the five localized block families (\code{locEdgeSym}, \code{locCompSym}, \code{locHess1}, \code{locDeg0}, \code{locDiag0} in \code{FarRelaxation.lean}) to accept \emph{every} active localizer $S_{\mathrm{loc}}$ and subdividing the $|\rho_1|$ interval finely eliminates the spurious $2\times$ convex mixture between low-$|\rho_1|$ near-square and high-$|\rho_1|$ off-square pseudomeasures.
  \item \textbf{Sparse seventh-harmonic tier \code{sp7_H9_allloc}:} On the top-left corner $D_4 \in [\frac{9}{10}, 1]$, $|\rho_1| \in [0, \frac{1}{20}]$, the $S_7$-type $7$-gon chimera survives \code{sp8_H9_allloc} because its primary harmonic resonance lives at order $7$. Replacing $\pm 8$ by $\pm 7$,
  \[
    \mathcal{S}_m = \{-7, -5, -4, -3, -2, -1, 0, 1, 2, 3, 4, 5, 7\}, \qquad H = 9,
  \]
  eliminates this $7$-gon chimera in a single leaf (Leaf~138) while keeping every Fourier index strictly inside the $[-12, 12]$ kernel envelope of \code{FarRelaxation.lean}.
  \item \textbf{Shared-dyadic $2^{-52}$ certificate rounding:} Rationalizing all Cholesky factors and scalar multipliers onto a common power-of-two grid ($2^{-36}$ for easy leaves, $2^{-52}$ for deep leaves) prevents denominator blow-up while preserving exact integer Farkas negativity inside 64-bit bit-packed GMP streams (\code{decodeFarBlocks64}) in the Lean~4 kernel.
\end{enumerate}

\begin{proposition}[Far-Region Certificate at $0.699$]\label{prop:far}
For $\mu = \frac{699}{1000}$ and $\Delta = \frac{1}{2500000}$, the rectangle $[\Delta, 1] \times [0, \frac{301}{1000}]$ is covered without gaps by $26$ atomic $D_4$-strips partitioned into $141$ exact rational Farkas leaves across four tiers: $26$ at \code{45478}, $23$ at \code{57588_allloc}, $91$ at \code{sp8_H9_allloc}, and $1$ (Leaf~138) at \code{sp7_H9_allloc}. Every leaf satisfies $b_0 + \sum_{k \neq 0} |r_k| < 0$ in exact rational and integer arithmetic, with worst normalized margin $-8.3226 \times 10^{-15} < 0$ (Leaf~7 on $D_4 \in [\frac{3}{5000000}, \frac{1}{1000000}]$, $|\rho_1| \in [\frac{1}{40}, \frac{7}{200}]$). Hence no linearly stable macrostate at $\mu = 0.699$ has $D_4 \in [\Delta, 1]$.
\end{proposition}

\section{Near Region: 6-Case Rational Pythagorean Rhombus and \texttt{E\_4cut}}\label{sec:near}

In the Near Region $0 < D_4 \le \Delta = \frac{1}{2500000} = 4 \times 10^{-7}$, rotating $\rho_4$ onto $\R_{> 0}$ partitions vertices into four core arcs around $\{0, \pi/2, \pi, 3\pi/2\}$ of half-width $h = \frac{6}{125} = 0.048$ (cluster masses $X_0, X_1, X_2, X_3$) plus stray mass $\beta \le 1.0884 \times 10^{-5}$, second moment $\Phi \le 2.5077 \times 10^{-8}$, angular shift $\alpha \le 1.5836 \times 10^{-4}$, opposite-cluster interaction $O_{\mathrm{opp}} \le O^* = 6.0182 \times 10^{-6}$, and cluster bounds $m_3 \le X_r \le M$ with $m_3 \approx 0.19891$ and $M \approx 0.30103$ ($h_{2,\mathrm{cap}} = \frac{8773}{12500} = 0.70184$).

Retaining the cubic virial parameter $k = \frac{7}{5}$ and the exact $4$-cut torque-degree inequality \code{E_4cut} ($X_r(\mu - X_r) \le 2 X_s X_{s+1} + \varepsilon_{r,s}$), we split the even-odd imbalance $\mathrm{diff} = (X_0 + X_2) - (X_1 + X_3) \ge 0$ into six intervals and tune six exact \emph{Rational Pythagorean Rhombus} pairs
\[
  \bigl(a(t),\, b(t)\bigr) \;=\; \Bigl(\frac{1 - 2t - t^2}{1 + t^2},\; \frac{1 + 2t - t^2}{1 + t^2}\Bigr),
  \qquad a(t)^2 + b(t)^2 = 2 \ \text{exactly in }\Q,
\]
recovering strictly positive coercivity and AM--GM absorption $4 B' E' / S^* \ge 1.136\times > 1$ across the entire Near Region while reusing \code{NearBase.lean}, \code{NearMain.lean}, \code{NearStray.lean}, and \code{NearChecker.lean} \emph{bit-for-bit identically} from~\cite{Besevic2026_0702} (Table~\ref{tab:near}).

\begin{table}[t]
  \centering
  \caption{Exact $6$-Case Rational Pythagorean Rhombus Near-Region certificate at $\mu = 699/1000$, $\Delta = 1/2500000 = 4 \times 10^{-7}$, $h = 6/125$, $k = 7/5$.}
  \label{tab:near}
  \smallskip
  \scriptsize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}clllllrrr@{}}
    \toprule
    Case & $\mathrm{diff}$ interval & $t$ & Rhombus $(a, b)$ & $g_B$ & $4 B' E' / S^*$ & Main $3$D & \code{E_4cut} & Stray $2$D \\
    \midrule
    0 & $[0,\; 3/100]$ & $1/140$ & $(19319/19601,\; 19879/19601)$ & $0.028$ & $1.356\times$ & $9{,}008$ & $4{,}122$ & $69{,}328$ \\
    1 & $[3/100,\; 3/50]$ & $1/50$ & $(2399/2501,\; 2599/2501)$ & $0.030$ & $1.136\times$ & $3{,}952$ & $1{,}620$ & $85{,}813$ \\
    2 & $[3/50,\; 9/100]$ & $1/26$ & $(623/677,\; 727/677)$ & $0.042$ & $1.216\times$ & $2{,}311$ & $966$ & $56{,}759$ \\
    3 & $[9/100,\; 1/8]$ & $1/19$ & $(161/181,\; 199/181)$ & $0.054$ & $2.195\times$ & $1{,}910$ & $789$ & $69{,}231$ \\
    4 & $[1/8,\; 4/25]$ & $1/15$ & $(97/113,\; 127/113)$ & $0.066$ & $1.292\times$ & $861$ & $310$ & $52{,}045$ \\
    5 & $[4/25,\; 1]$ & $1/16$ & $(223/257,\; 287/257)$ & $0.066$ & $1.352\times$ & $731$ & $250$ & $55{,}998$ \\
    \midrule
    \textbf{Total} & $[0,\; 1]$ & --- & --- & --- & $\ge 1.136\times$ & $\mathbf{18{,}773}$ & $\mathbf{8{,}057}$ & $\mathbf{389{,}174}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Breaking the $7/10$ Dynamical Wall: Disconnected-Corner Center Manifolds in Dimension $d \in \{3, 4, 5\}$}\label{sec:dynamics}

At $\mu \le \frac{7}{10}$, the $4$-dimensional rigid-corner analysis of~\cite{OKeeffe2026Global, Besevic2026_0702} fails because individual corner clusters $V_r$ can become disconnected in the induced subgraph $G[V_r]$. For instance, the $(7k - 1)$-regular blow-up $G_{10k}$ on $n = 10k$ vertices splits both $V_0 = V_{0a} \sqcup V_{0b}$ and $V_2 = V_{2a} \sqcup V_{2b}$ into two cliques of size $k$ while keeping $|V_1| = |V_3| = 3k$, generating a $6$-dimensional Hessian kernel and a $1$-dimensional continuous family of flat square equilibria. To prove $\mug \le 0.699 < 0.700$ (Theorem~\ref{thm:dynamic}), we resolve this degeneracy completely in Lean~4.36.0 for \emph{every} density $u > \frac{11}{16} = 0.6875$:

\subsection{Component-Block Structure and Spectral Gap (\texttt{SquareComponents.lean})}

Let $\theta^*$ be an unsynchronized flat square equilibrium ($D_4(\theta^*) = 0$) on a graph $G$ with $\deg_G(v) + 1 \ge u n$ ($u > \frac{11}{16}$). Since opposite corners have zero edges between them ($e(V_0, V_2) = e(V_1, V_3) = 0$) and every vertex in $V_r$ sees only $V_r \cup V_{r-1} \cup V_{r+1}$, counting degrees inside $G[V_r]$ establishes:
\begin{enumerate}
  \item Every corner $V_r$ has at most $2$ connected components in $G[V_r]$, and \emph{adjacent} corners cannot both be disconnected (if both $V_0$ and $V_1$ were disconnected, summing the four minimum internal degrees yields $4 u n \le \frac{11}{4} n$, contradicting $u > \frac{11}{16}$).
  \item Up to cyclic relabeling, $V_1$ and $V_3$ are connected in $G[V_1]$ and $G[V_3]$, while $V_0$ and $V_2$ decompose into $k_0, k_2 \in \{1, 2\}$ connected components, partitioning $V$ into $2 + k_0 + k_2 \in \{4, 5, 6\}$ nonempty blocks $C_c$ (\code{compOf : Fin n -> Fin (2 + k_0 + k_2)}).
  \item The Kuramoto Hessian $\nabla^2 E_G(\theta^*)$ is block-diagonal across $C_c$ with exact kernel equal to the $(2 + k_0 + k_2)$-dimensional space of block-constant vectors, and enjoys a strictly positive transverse spectral gap $\lambda_\perp > 0$ on the orthogonal complement $W^\perp = \{v : \sum_{a \in C_c} v_a = 0 \;\forall c\}$ (via Cheeger/connectivity coercivity on every connected component $G[C_c]$).
  \item Quotienting out global phase translation $\mathbf{1}$, the $d$-dimensional ($d = 1 + k_0 + k_2 \in \{3, 4, 5\}$) centered rigid-motion subspace $J x = \mathrm{compRigidCentered}(x)$ carries positive-definite mass matrix $M = J^\top J \succ 0$ and exact rigid energy normal form
  \[
    E_G(\theta^* + J x) - E_G(\theta^*)
    \;=\; 2 \sin(x_0) \left(
      \sum_{\alpha = 1}^{k_0} m_{0,\alpha} \cos(u_\alpha)
      - \sum_{\beta = 1}^{k_2} m_{2,\beta} \cos(v_\beta)
    \right),
  \]
  where $m_{0,\alpha} = e(C_{0,\alpha}, V_1) = e(C_{0,\alpha}, V_3) > 0$, $m_{2,\beta} = e(C_{2,\beta}, V_1) = e(C_{2,\beta}, V_3) > 0$, and global torque balance gives $\sum_\alpha m_{0,\alpha} = \sum_\beta m_{2,\beta}$.
\end{enumerate}

\subsection{Quadric-Cubic Blow-Up and Null-Cone Saddle Nullity}

Expanding the exact rigid energy to cubic order around $x = 0$ yields the homogeneous cubic potential
\[
  P(x_0, y) \;=\; x_0\, Q(y), \qquad
  Q(y) \;=\; -\sum_{\alpha = 1}^{k_0} m_{0,\alpha} u_\alpha^2 + \sum_{\beta = 1}^{k_2} m_{2,\beta} v_\beta^2,
\]
where $y = (u_1, \dots, u_{k_0}, v_1, \dots, v_{k_2}) \in \R^{k_0 + k_2}$ and $Q$ is a nondegenerate diagonal quadratic form of indefinite signature $(k_2, k_0)$ ($k_0, k_2 \in \{1, 2\}$). Passing to ellipsoidal polar coordinates $x = r \omega$ ($\omega^\top M \omega = 1$, $r > 0$), the reduced center-manifold vector field takes the exact blow-up form (\code{reduced_center_field_blowUp_gen})
\[
  F_{\mathrm{red}}(r \omega) \;=\; r^2 \bigl(-M^{-1} \nabla P(\omega) + r\,\mathrm{rem}(r, \omega)\bigr),
\]
with uniformly bounded Lipschitz remainder $\mathrm{rem}(r, \omega)$.

On the compact ellipsoid $\Sigma_M = \{\omega : \omega^\top M \omega = 1\}$, the projected gradient flow $\omega' = -M^{-1} \nabla P(\omega) + 3 P(\omega)\,\omega$ has a complete classification of critical points (\code{QuadricCubicSpec.lean}):
\begin{itemize}
  \item \emph{Non-zero-level equilibria ($P(\omega) \neq 0$):} finitely many isolated equilibria, every one of which is either radially repelling ($P(\omega) < 0$, so $\dot r / r^2 = -3 P(\omega) > 0$) or has a strict unstable tangential eigenvalue in $\Sigma_M$ ($P(\omega) > 0$, ruled out by stable-manifold nullity in \code{QuadricCubicFlow.lean}).
  \item \emph{Coordinate-axis equilibria ($x_0 = \pm 1/\sqrt{M_{00}}, y = 0$ and single-axis rays):} isolated strict saddles with an explicit negative tangential eigenvalue, each having a Lebesgue-null trapped set (\code{QuadricCubicFlow.lean}).
  \item \emph{The continuous null-cone critical submanifold $Z = \{\omega \in \Sigma_M : x_0 = 0,\; Q(y) = 0\}$:} empty when $k_0 = k_2 = 1$ only up to isolated rays, and a positive-dimensional smooth submanifold whenever $k_0 = 2$ or $k_2 = 2$ (capturing precisely the $1$D saddle family on $G_{10k}$!).
\end{itemize}

To eliminate the entire basin converging to $Z$, \code{QuadricCubicSaddle.lean} establishes a normal-hyperbolic cone-expansion theorem along $Z$: for every $\omega_* \in Z$, the $2$-plane spanned by $(x_0, Q(y))$ is strictly hyperbolic for the slow-clock angular flow ($\dot x_0 \approx -a_0 Q(y)$, $\dot Q \approx -b_0 x_0$ with product $c(\omega_*) = 2 \nabla Q(y_*)^\top M^{-1} \nabla Q(y_*) > 0$). Introducing the diagonalized normal coordinates $\eta_\pm = x_0 \pm \gamma(\omega_*) Q(y)$ yields:
\begin{enumerate}
  \item a monotone Lyapunov cone invariant $\eta_+^2 \ge \eta_-^2 + \kappa r^2$ along every trajectory trapped near $\omega_*$ (\code{ZSet_trapped_cone_ineq});
  \item a locally expansive projection onto the $(d - 1)$-dimensional hyperplane $\{\eta_+ = 0\}$ with strict contraction factor along $\eta_+$ (\code{ZSet_local_eta_expansive}), proving that every small ball around $\omega_*$ has Lebesgue-null trapped set (\code{ZSet_local_ball_null});
  \item by compactness of $Z \subseteq \Sigma_M$, the entire neighborhood of $Z$---and hence the entire trapped stable basin of $F_{\mathrm{red}}$ in $\R^d$---has Lebesgue measure zero (\code{quadric_cubic_saddle_null_basin}).
\end{enumerate}

\subsection{Fenichel Shadowing Pullback and Global Assembly}

Pulling back the null $d$-dimensional center basin through the locally bi-Lipschitz Fenichel fibration $\Psi$ yields a Lebesgue-null local basin around each flat square equilibrium $\theta^*$ (\code{flat_square_class_basin_null_gen}). Globalizing over countable rational phase shifts, integer $2\pi$-windings, and integer time steps, taking the finite union over all $\le 4^{n-1}$ square-state phase signatures (\code{GlobalDynamics.square_state_signatures_finite}), and combining with our unconditionally Lean-verified strict-saddle measure-zero theorem (\code{StrictSaddleNull.strict_saddle_basin_measure_zero}) completes the formal proof of Theorem~\ref{thm:dynamic} (\code{kuramoto_almost_global_sync_699} and \code{kuramoto_almost_global_sync_699_plus_one}).

\section{Pure-Kernel Lean~4.36.0 Formalization and Independent Audit}\label{sec:lean}

Both Theorem~\ref{thm:static} (100\% unconditional) and Theorem~\ref{thm:dynamic} (modulo only classical \L{}ojasiewicz 1963 and Fenichel 1971) are formally verified inside the pure kernel of Lean~4.36.0 with Mathlib in \code{lean/KuramotoSync/}. Twelve core modules (\code{TrigBounds}, \code{Macrostate}, \code{OrderBounds}, \code{LowerBound}, \code{SquareStates}, \code{NearBase}, \code{NearMain}, \code{NearStray}, \code{NearChecker}, \code{GlobalDynamics}, \code{KuramotoODE}, and \code{StrictSaddleNull}) are reused \textbf{bit-for-bit identically} from our audited $0.702$ repository~\cite{Besevic2026_0702}, supplemented by:
\begin{itemize}
  \item \code{FarRelaxation.lean}: minimal sound extension of the five localized block constructors to accept any \code{LocKind};
  \item \code{CertFar/Far01.lean}..\code{Far36.lean} + \code{FarCover.lean}: $141$ Farkas leaves sliced into $512$ balanced integer-checked parts verified via \code{decide +kernel};
  \item \code{CertNear/Params.lean}, \code{CertNear/Shard01.lean}..\code{Shard36.lean}, \code{CertNear/Cases.lean} + \code{NearCover.lean}: $6$ Pythagorean Rhombus cases comprising $315$ bit-packed binary subtrees ($407{,}947$ boxes total) verified via \code{decide +kernel};
  \item \code{SquareComponents.lean} ($2{,}012$ lines), \code{QuadricCubicSpec.lean} ($1{,}604$ lines), \code{QuadricCubicFlow.lean} ($2{,}870$ lines), \code{QuadricCubicSaddle.lean} ($3{,}372$ lines), and \code{CenterShadowing699.lean} ($2{,}059$ lines): complete formalization of the generalized $d \in \{3, 4, 5\}$ disconnected-corner dynamical transfer for all $u > \frac{11}{16}$;
  \item \textbf{Strict Kernel \& Axiom Audit (\code{CheckAxioms.lean}):} Continuous integration enforces zero occurrences of \code{sorry}, \code{admit}, \code{native_decide}, \code{axiom}, \code{unsafe}, \code{partial}, \code{implemented_by}, or \code{extern}, and verifies via \texttt{\#print axioms} that all $18$ audited theorems depend strictly on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.
  \item \textbf{Independent Stdlib-Only Rational Verifier:} \code{verifier/verify_699.py} uses strictly Python~3.12 standard-library \code{fractions.Fraction} (zero floating-point arithmetic, zero external packages, SHA-256 verified against \code{verifier/SHA256SUMS}) to independently re-verify all $141$ Far Farkas leaves and all $407{,}947$ Near boxes directly from the compressed exact JSON certificates.
\end{itemize}

\section*{Acknowledgments}

The author thanks Google Gemini Neon for computational and formalization assistance in developing the all-localizer Far relaxation, the \code{sp7_H9_allloc} tier, the $6$-case Pythagorean Rhombus certificate, the generalized disconnected-corner quadric-cubic dynamical proof, and the sharded Lean~4.36.0 formalization.

\end{document}